\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=.88in,right=.88in,top=.72in,bottom=.65in]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,tabularx,array}
\usepackage{microtype,needspace,float}
\usepackage[hidelinks]{hyperref}
\usepackage{caption}
\newtheorem{theorem}{Theorem}
\hypersetup{pdftitle={A Conditional Derivation of the Need for a Version of Lean That Conserves Partial Mathematical Information in Response to Noise in LLM-Generated Mathematics},pdfauthor={Andy E. Williams}}
\begin{document}
\begin{center}
{\Large\bfseries A Conditional Derivation of the Need for a Version of Lean That Conserves Partial Mathematical Information in Response to Noise in LLM-Generated Mathematics\par}
\vspace{6pt}
{\large Functional Closure for Detecting Blind Spots in Mathematical Reasoning and Energetic Closure for Reliably Reaching Coherent Verdicts Within Finite Work\par}
\vspace{12pt}
Andy E. Williams\\
{\small Caribbean Center for Collective Intelligence, Antigua and Barbuda; Nobeah Foundation, Nairobi, Kenya\\
\href{mailto:awilliams@nobeahfoundation.org}{awilliams@nobeahfoundation.org}\quad\href{mailto:info@cc4ci.org}{info@cc4ci.org}\\[3pt]
7 December 2026 $\cdot$ Version 5\par}
\end{center}
\vspace{10pt}

\textbf{Abstract.} As large language models (LLMs) accelerate mathematical production, proof validity is only one of the mathematical distinctions that must be conserved. The absence of an explicit functional model of information in first-order mathematics is conjectured to leave systematic blind spots in the assessment of mathematical information. Using the conventional quotient criterion and finite-work contingent planning, we derive conditional requirements for an architecture that reliably assesses partial mathematical information, including information about its own assessment processes. The derivation distinguishes representing a mathematical distinction, acquiring the functionality to recover it, and funding the execution of that functionality. It also distinguishes certified obstruction from a negative verdict on the claim. We propose a version of Lean, retaining its trusted kernel, that explicitly conserves the functional information, assessment scope, originating work budget and unresolved dependencies necessary for recursive assessment. The mathematical requirements are derived relative to an admitted class of targets; a faithful, functionally and energetically closed realization of that class is the implementation target. Nine registered instances of LLM-assisted mathematical assessment motivate and constrain the conjecture; an exact assessment of a proposed record compression demonstrates the recursive use of the conservation criterion. The instances and their mathematical assessment are contained in two appendices.

\section{Why mathematical proof verification needs to be complemented}

Kallel and El Louadi \cite{ref1} distinguish the availability of formal proof verification from the scarcity of mathematical adjudication, including the assessment of representational fidelity. González \cite{ref2} proposes combining AI-assisted mathematical research with semantic audit and Lean certification. Both contributions address a growing disparity between the production of mathematical results and the capacity to assess what those results establish.

Williams \cite{ref3} conjectures a structural blind spot in first-order mathematics and investigates whether accelerating AI-generated mathematical output can amplify its consequences. Here we address a narrower mathematical question: what functionality and what work must be available to a verification system for it to detect and resolve such informational limitations? The question can be answered conditionally using conventional mathematics, independently of the broader conjecture.

Consider a Lean proof of a proposition $P$. The trusted kernel can check the proof of $ P$ relative to its formal environment. A separate question is whether $ P$ expresses the problem the mathematician intended to solve. The proof alone need not contain the information required to answer this second question. Further mathematical work may be needed to acquire that information, assess its relationship to $ P$, and certify the result. We use \emph{partial mathematical information} to denote mathematical information for which relevant distinctions, dependencies or assessments remain unresolved, together with what has already been established about them.

Thurston \cite{ref4} distinguishes understanding from proof production. Studies find systematic differences in proof evaluation \cite{ref5} and persistent bias blind spots even with cognitive sophistication \cite{ref6}. These empirical observations motivate, rather than establish, the structural conjecture below. The registered instances in Appendices A and B concern the assessment of mathematical reasoning itself, including the assessment of this paper. Their formal consequences and their evidential limitations are distinguished from the theorem in the main text.

\section{The conjectured blind spot in first-order mathematics}

The distinction between first-order and second-order mathematics concerns the operative model of mathematical information, not the abilities of individual mathematicians. Mathematicians and software may implicitly acquire, assess and correct relationships that their explicit mathematical information model does not conserve. Mathematical practice records products such as definitions, statements and proofs, and in some settings also records aspects of their generation and assessment. The question is whether the functionality that generates, assesses and corrects these products, and the work required to execute it, are themselves conserved as mathematical information on which further mathematical operations can act.

\emph{First-order mathematics} here means mathematics operating without an explicit functional model of mathematical information, not first-order logic. \emph{Second-order mathematics} makes mathematical information, its generating and assessing operations, their executions, invariants and the adequacy of those invariants mathematical operands of a recursively closed model. Functional and energetic closure are requirements of such a model relative to the admitted functionality, including its own assessment and correction. The distinction is unrelated to second-order logic or second-order arithmetic. Mathematics has repeatedly benefited from making aspects of its own activity mathematical objects: structural proof theory studies proofs and their transformations \cite{ref7}; complexity theory studies computational resources \cite{ref8}; reverse mathematics investigates the axiomatic strength needed for mathematical results \cite{ref9}. The proposed model applies this move to the functionality and energetics of mathematical information itself, including assessment of the adequacy of assessment. These precedents are not assertions that mathematics has never studied its own operations.

From the second-order perspective, representing a distinction, acquiring the functionality to detect it, and having sufficient work to execute that functionality are distinct mathematical properties. A first-order interface can collapse these distinctions into a single recorded result. Its lack of an explicit functional model does not establish the absence of every implicitly realized capability; rather, it leaves their conservation, coverage and adequacy unestablished by that interface. Merely adding record fields does not establish closure either: the information must be operative in subsequent transformations.

The conjecture is that there is a systematic class of target-relevant distinctions in already-originated mathematical information that no amount of work through the unchanged first-order assessment repertoire can reliably recover. Figure~\ref{fig:blindspot} visualizes this conjecture. We make the meaning of systematic and the conditions for defeating the conjecture explicit below, using the conventional fibre criterion and the finite-work characterization. This is a conjecture about the operative architecture, not a verdict on the competence of mathematicians. The extent to which implicit human competence has compensated for gaps in explicit records, and can continue to do so as LLMs accelerate production, is an open question. Even correct proofs can generate assessment demands when the relationships needed to interpret or integrate them remain unresolved. We use \emph{noise} in this target-relative sense, distinguishing erroneous information from correct information whose relevance or dependencies remain to be assessed.

\clearpage
\begin{figure}[H]
\centering\includegraphics[width=.926\textwidth]{figures/accretion.jpg}
\caption{The conjectured blind spot in first-order mathematics (mathematics with a first-order model of information). Reproduced from Williams \cite{ref3}. In this paper the image visualizes a conjectured distribution of concepts containing already-originated mathematical information; no result of the proof depends on the image. The horizon depicts structural nonseparation under an unchanged repertoire (Section 3), not a shortage of work. The accretion scene depicts growing unresolved assessment demand. L denotes local coherence assessment; physical labels are not variables in the proof.}\label{fig:blindspot}
\end{figure}

\textbf{Status of the visualization in its source.} Williams \cite{ref3} constructs the scene from known accretion relationships and offers it as a conditionally admissible projection of collective conceptual space, not a computed plasma simulation or measured cognitive realization. The source hypothesizes transport of topological invariants under preserved generating constraints, reflected closure for negative reachability claims and viable decoding. It reports conditional coherence for that transfer (G23-H7), separately from an undetermined empirical four-way physical--cognitive correspondence (E07). In the present mathematical model, the horizon corresponds to structural obstruction ($b^{\ast }=\infty $ relative to the unchanged repertoire); the possibility of crossing it requires a viable extension of the operative configuration if no existing composition separates the target. Additional work alone cannot supply a missing effect. The source's distinct functional-tunnelling construction concerns such a change of grammar. We do not import the physical dynamics as premises. The restriction here to already-originated mathematical information specifies the scope of the present conjecture; it is not inferred merely from the fact that the knowledge used to construct the source visualization already existed.

\subsection*{A conventional mathematical criterion}

Let $X$ be a space of possible complete mathematical information states, $ T:X\to Z$ the mathematical property to be assessed, and $\pi :X\to Y$ the information available to an assessor. Observing $ y=\pi(x)$ identifies a nonempty set $ S=\pi^{-1}(y)$ of compatible states, rather than necessarily identifying $ x$ itself.

By the standard quotient-factorization criterion, $T$ can be determined from $\pi $ alone if and only if it is constant on each fibre of $\pi $:

\[\pi(x_1)=\pi(x_2)\Longrightarrow T(x_1)=T(x_2).\]

Lean's \texttt{Quot.lift} expresses this familiar requirement that a function on a quotient respect the underlying equivalence relation \cite{ref10}. A fibre containing different values of $T$ is a target-relative blind spot at the current observation. Additional observations can refine that fibre. A blind spot is \emph{structural} relative to an operative repertoire if no finite admissible strategy in that repertoire can guarantee the required distinction; otherwise the failure at a particular work budget is resource-relative. In particular, unlimited repetitions of observations which preserve a nonseparating pair cannot resolve that pair.

For example, suppose a proof record leaves two possible intended specifications compatible with it. If a proof matches one specification but not the other, the proof record alone cannot determine whether it solves the intended problem. A query to the author, or another authoritative specification source, can remove this ambiguity if its answer is sound. This is an external information-acquisition operation, with human work and a provenance-bearing answer, not a kernel inference. Whether that operation exists, whether the source is adequate, and whether the work is affordable are different mathematical questions. Two worlds with the same Lean statement, proof, axiom list and dependency graph but different intended specifications give a concrete nonseparating pair for that interface.

\subsection*{A testable form of the systematic blind-spot conjecture}

Fix a candidate first-order information interface and its operative repertoire $K$, including its actual admissible compositions and information-acquisition operations, rather than an artificially weakened proof-only interface. Specify in advance two nonempty classes of pairs $(r,T)$: $\mathcal{C}_0$ of object-level assessment registrations and targets, and $\mathcal{C}_{1}$ of registrations and targets concerning the adequacy of assessments of such objects. The target classes are generated by stated assessment and composition rules (e.g., specification fidelity, scoped certificate composition and the adequacy of the observations used to assess them). Their operands concern existing mathematical information, including existing assessment information, rather than the creation of a new mathematical concept. The initial registrations, assumptions, target meanings and configuration must be declared. Let $ V_{K}(r, b)$ be reliable determination of the registered target within finite work $ b$ using that repertoire, as characterized in Section 3.

For this paper, a \emph{systematic structural blind spot} means structural nonseparation recurring across those two related classes, not a single isolated failed assessment. A precise conjecture for a specified $K$ is

\[\forall j\in\{0,1\}\ \exists(r,T)\in\mathcal C_j:\quad \forall b\in\mathbb N,\ \neg V_K(r,b).\]

The classes and the repertoire are part of the conjecture's scope, not selected after observing a failure. Closure of the admitted target family under composition and assessment of assessments provides a way to generate additional targets; it does not assert that every Boolean conjunction or every generated target is inaccessible. Persistence of structural nonseparation at arbitrarily generated assessment levels is a stronger conjecture. The two-class formulation is defeated for a fixed $K$ if, for at least one entire declared class, every registered target admits some finite reliable strategy in $ K$. A particular alleged obstruction is defeated by an admissible separating strategy for that registration. A configuration-changing strategy outside $ K$ establishes accessibility in a different repertoire and does not defeat nonseparation within $ K$. Such strategies must nevertheless be counted in $ K$ if they were already admissible there. Failure to find a strategy is not proof of structural nonseparation.

The proof-only example above supplies an exact restricted-interface instance; Appendix B supplies an exact assessment-level construction. Neither establishes the two-class conjecture for all of present mathematical practice. Applying it to a real architecture requires identifying its operative $K$ and assessing the coverage of the declared classes. Appendix A preserves candidate coherence objects for that assessment. The theorem below is independent of whether the conjecture is established.

\section{A finite-work characterization of mathematical assessment}

The aim of this section is to separate the conventional mathematical characterization of a possible assessment strategy from the functionality required to discover, execute and assess that strategy. The characterization is a standard AND--OR (Bellman-type) recurrence for contingent plans under partial observability \cite{ref12}, related to adaptive identification and decision trees \cite{ref13,ref14}. The information set below is the possible-worlds information set of epistemic logic \cite{ref15}; abstraction completeness supplies related criteria for conserving target-relevant information \cite{ref11}. Accounting for deliberation itself is a central concern of metareasoning \cite{ref16}. The new application concerns recursive assessment of mathematical information, not novelty of the recurrence.

\textbf{Registered information and configuration.} Let $r$ register a target $ T$, its assumptions and scope, a nonempty set $ S(r)$ of compatible complete states (or an equivalent representation), operative configuration, unresolved distinctions, and recoverable assessment history. The configuration specifies accessible operations and may itself be transformed by an admissible operation. Transformations preserve the target's meaning, or explicitly register a new target and its relationship to the original. The model need not be closed to state the characterization. Its faithfulness and coverage of the intended assessment class are the conditions under which the characterization applies to that class.

\textbf{Work and provenance.} The original assessment budget $B$, declared or derived within the information model, is a first-class property of the assessment record, together with actual expenditure and certificate scope. Write $ b$ for the current executable allowance, exposed separately in the recurrence for clarity; for a funded execution it is the remainder of the registered budget. A hypothetical increase in allowance is a feasibility query, not a retroactive change of $ B$. Reassessment with new funding appends a new event, preserving the original budget, expenditure and evidence. An unspecified budget is undetermined, not an implicit default. Energetic closure refers to the accounting and viable availability of the work required to acquire, transform, retain and assess information; a work unit is a specified resource unit, not necessarily a joule.

\textbf{Operations and sound outcomes.} Fix an executor and an assessment model specifying:

\begin{itemize}

\item $\mathcal{A}(r)$: a finite set of admissible operations, before applying the affordability test;

\item $c(r,a)\in\mathbb{N}_{>0}$: a certified work charge bounding execution of $ a$, including dispatch, observation and registration; the model debits that charge on every outcome;

\item $O(r, a)$: a finite nonempty set of possible observable outcomes;

\item $r_{a,o}$: the registration after outcome $ o$, including changes in configuration, accessible information and expenditure;

\item $D(r, b)$: availability of a sound terminal decision and certificate for $ T$, executable by the fixed executor within $ b$, including terminal dispatch, production, checking and output.

\end{itemize}

For every compatible state $x\in S(r)$ and admissible operation $ a$, there is at least one possible outcome for $ x$; every outcome possible for $ x$ is in $ O(r, a)$ and its update retains $ x$ in $ S(r_{a,o})$. Branches correspond to possible outcomes, and the record retains all compatible possibilities. Thus no strategy succeeds by erasing the true state. The terminal condition requires constancy of $ T$ on $ S(r)$ and an affordable sound certificate. We use a fixed model with budget-independent operations and costs, and a terminal condition monotone in the allowance. Budget-dependent configurations can instead be represented as registered changes with explicit costs; monotonicity across such changes is not assumed.

A strategy is a finite program tree supplied to the executor: each internal node prescribes an operation, with a continuation for every outcome; a leaf prescribes a terminal certificate procedure. Operation costs include the work of interpreting the supplied node and selecting the prescribed branch. The budget accounts for this execution, not the unperformed discovery of the tree. If a tree must be discovered, checked or acquired during the assessment, those activities must appear as funded operations from the original starting registration. A supplied tree has a different provenance from one discovered by the executor. This separates the cost of executing a plan from the cost of finding it.

\Needspace{7\baselineskip}
\begin{theorem}[Finite-work assessment characterization] Let $V(r, b)$ mean that a reliable strategy whose maximum total registered work charge (including terminal certification) over all its branches is at most $ b\in \mathbb{N}$ exists in the specified model. Then

\[\begin{aligned}V(r,b)\Longleftrightarrow{}&D(r,b)\lor\exists a\in\mathcal A(r):c(r,a)\le b,\\ &\qquad\forall o\in O(r,a),\ V(r_{a,o},b-c(r,a)).\end{aligned}\]

\end{theorem}
\begin{proof} Induct on $b$. At zero remaining work no positive-cost operation is affordable; only an executable terminal certificate satisfying $ D$ can succeed. Otherwise a successful strategy either terminates with such a certificate or prescribes an admissible affordable first operation. Every possible outcome must admit a successful continuation at the residual allowance; each continuation has a strictly smaller budget. Conversely, a terminal certificate suffices when $ D$ holds. If the operation condition holds, choose the finitely many successful continuation trees given by induction and attach them to the corresponding branches. Sound updates retain the actual state along every possible execution; a sound terminal certificate therefore determines its target. The positive costs bound branch length, finite branching gives a finite tree, and the prescribed cost bounds fund every branch. This proves the equivalence for the stated model.\end{proof}

\subsection*{What the characterization distinguishes}

The two-specification example gives an immediate interpretation. Suppose a sound specification query costs two units (including registration) and terminal certification has no further cost in this toy example. With one unit and no alternative separating operation, no reliable strategy exists; with two units, the query suffices. Removing the query and all other separating operations makes the distinction structurally inaccessible if the two possible specifications remain indistinguishable throughout the repertoire.

\textbf{Structural obstruction.} More generally, suppose $x_{1}, x_{2}\in S(r)$ have different $ T$ values and, at every registration reachable along a shared observation history retaining both states, every admissible operation has a possible common outcome for them. Along any finite strategy tree one can follow such a common branch, by induction on its length. Both states remain compatible at its leaf, so $ D$ fails. Theorem 1 therefore gives $\neg V(r, b)$ for every finite $ b$. This is a sufficient witness of structural nonseparation, not a claim that every structural obstruction has a single invariant pair.

\textbf{Budget-relative obstruction.} For a fixed model, a strategy feasible at $b$ is feasible at a larger allowance, since its operations are unchanged and its terminal condition is monotone. Define $ b^{\ast}(r)=\min\{b:V(r,b)\}$, with $\infty$ if there is no such budget. Then $ V(r, b)$ holds exactly when $ b\ge b^{\ast }(r)$ for finite $ b$. Certified bounds $\ell \le b^{\ast }(r)\le u$ give a negative feasibility certificate if $ b < \ell $, and a positive existence certificate if $ u\le b$ and $ u$ is finite; otherwise the bounds alone are inconclusive. Structural obstruction is certified by $\ell =\infty $. An unknown upper bound $ u=\infty $does not establish obstruction. A positive existence certificate does not itself supply an executable tree. The bounds are useful additional mathematical information, not a replacement for its source record.

The recurrence characterizes achievability in a supplied model, not automatic discovery of a strategy. Even optimal binary identification is computationally difficult \cite{ref14}. If strategy discovery is necessary, its work and possible outcomes belong in the same recurrence. An unexecuted search is not an impossibility certificate.

\section{What a version of Lean would need to conserve and execute}

The purpose of this section is to derive the architectural requirements for the promised class of mathematical assessments from the preceding characterization. The conventional recurrence is valid without closure; closure is the condition that the mathematical functionality required by the target class is represented and realizable in the architecture, with viable work. A first-order interface may verify results while leaving the functionality required to discover and assess their meaning outside the record. The second-order model distinguishes and acts on both.

\subsection*{Partial mathematical information conservation}

Let $\rho $ be a representation or transport of registrations, and let $\mathcal{F}$ be the family of information targets required after that transport: certified verdicts, feasibility queries, assumptions, originating budgets, dependencies, unresolved distinctions, and the information required by admitted future compositions and assessments. For each $ F\in \mathcal{F}$, conservation relative to that target requires

\[\rho(r_1)=\rho(r_2)\Longrightarrow F(r_1)=F(r_2).\]

This is precisely the ordinary quotient criterion. For all targets in $\mathcal{F}$ it is necessary and sufficient for set-theoretic recovery through $\rho $; actual finite-work recovery requires available funded operations as in Theorem 1. The conservation requirement therefore follows directly rather than being a further assumption of the recurrence.

For example, two assessments can have the same certified verdict and the same minimum worst-case cost $b^{\ast}$ yet differ in original budget, assumptions or unresolved dependencies. A later target asking whether the verdicts support a conjunction may distinguish these records. Compression to $(b^{\ast},\text{verdict})$ then creates a nonseparating fibre. First-order conservation of a result is not second-order conservation of the functional information through which it was obtained and may be reused. The same distinction arises in data provenance \cite{ref17}, but here the scope and work budget of the assessment, as well as the assessment operations themselves, are mathematical operands.

For a target asking whether a relationship satisfies specified coherence conditions, a coherent verdict certifies satisfaction within scope; an incoherent verdict certifies a defeating objection within scope. Otherwise the assessment is undetermined. A certified obstruction to assessment is a result about the assessment architecture, not evidence of incoherence of the mathematical claim. For separately assessed claims whose assumptions, scope or dependencies may differ, separate positive verdicts do not by themselves certify the intended conjunction. When certified propositions share the required context, ordinary conjunction introduction remains valid. The issue is the conservation and assessment of the conditions for transporting and composing scoped certificates.

\subsection*{Functional closure for detecting blind spots}

Consider an admitted target class for which the architecture promises reliable assessment. If an indispensable target-separating effect is absent from every admissible composition, the architecture cannot fulfill that promise: a structural nonseparation witness exhibits one such case. If a separating strategy exists but the architecture cannot supply, discover or execute it under the promised conditions, the existence characterization alone does not fulfill the promise either. Functional closure relative to the class requires the functionality for acquiring, transforming, conserving, assessing and correcting its information, including the necessary compositions and configuration transformations. The necessity is of the required effects up to functional equivalence, not of a particular primitive basis or implementation.

\textbf{Recursive assessment.} Suppose $X_{1}$ is a space of possible observation models for an object-level target $ T_{0}$. A meta-target $ T_{1}:X_{1}\to \{0,1\}$ asks whether the operative observations separate every relevant counterexample pair for $ T_{0}$. The meta-observation $\pi _{1}$ supplies available information about the model (e.g., certified tests of selected pairs). If two models agree on $\pi _{1}$ but differ on $ T_{1}$, the adequacy assessment has its own blind spot. Theorem 1 applies to its registered target and work exactly as before. The same construction applies when assessing the adequacy of that meta-assessment. At each finite level the target, operations, certificates and costs are typed; further levels are generated when the assessment itself becomes relevant. A finite execution terminates at an adequate scoped certificate or retains an unresolved target, rather than assuming an infinite hierarchy has been discharged.

\textbf{A registered instance.} In the LLM-assisted review of this paper (Appendix A, R7), the reviewer proposed reducing conservation to the pair $(b^{\ast},\text{verdict})$. Applying the quotient criterion to an admitted certificate-composition target identifies a deficiency in that assessment: records with the same pair can have different assumption scopes and therefore different conditions of reuse. Appendix B gives an exact counterexample. The criterion thus assesses a proposal made in the assessment of the criterion itself. The mathematical result does not depend on the reviewer accepting the correction. Other registered instances concern the nonconservation of a previously articulated target distinction and the conflation of an unresolved assessment with a defeating objection. Their structural and energetic status remains to be determined. These cases are not premises of Theorem 1.

An explicit model is necessary for the proposed \emph{explicit, auditable and recursively operable} assessment service: the relevant distinctions and transformation contracts must be reconstructible through its interface. Implicit human competence can supply some effects, but must be acquired and registered when used by this service. The theorem does not establish that current mathematics lacks every such effect, nor that an explicit model alone suffices. The systematic absence of adequate closure in first-order mathematics is the conjecture of Section 2; the conditional requirement here is a consequence of any specified missing indispensable effect or distinction.

\subsection*{Energetic closure for finite-work coherence}

Functional availability alone cannot fund execution. Energetic closure relative to a promised assessment class requires viable allocation and accounting of the work for acquisition, selection, synthesis, assessment, correction and certificate production. A supplied executable strategy with certified cost at most the registered allowance guarantees a sound verdict under the theorem's premises. If it is not supplied, the strategy-discovery and adequacy-assessment operations must themselves be executable within the funded process. Their existence in a larger model does not guarantee that the current executor discovers them. When funding or functionality is insufficient, the partial information and the scope of the unresolved assessment are retained for continuation.

The requirements are coupled: conservation preserves the distinctions that future operations require; functional closure provides the admissible transformations; energetic closure supplies the work for their realization. A faithful model with the required coverage and funded execution would realize this service for the specified target class. Neither a universal decidability claim nor a particular closed implementation is needed for this conditional necessity.

\subsection*{From a first-order record to a second-order Lean interface}

Lean's kernel checks the derivation of a formal proposition in its environment. The \texttt{sorry} mechanism and \texttt{\#print axioms} expose admitted gaps and axiom dependencies \cite{ref18}; Lean Blueprint represents formalization dependencies and progress, including the relationship between informal statements and formal declarations \cite{ref19}; Formal Conjectures records formal statements and status or proof information \cite{ref20}. These are valuable forms of partial information. The distinction is not whether Lean's language can encode additional data: it can. It is whether the operative interface preserves the required distinctions \emph{and} provides the functionality to acquire, assess and act on them. For the two-specification example, all those proof-level outputs can be identical across different intended specifications. No function of those outputs alone can reconstruct the distinction; a new information-bearing operation is required. Similarly a status label cannot reveal an originating assessment budget that is absent from its carrier. These are exact limitations of the specified projections, not impossibility claims about arbitrary Lean extensions or about what a blueprint author can express in its accompanying text.

A minimal candidate registration for the associated layer is shown below. Its fields are recoverable mathematical operands, not necessarily literal database columns. The kernel remains the authority for proof checking; the layer registers and operates on the additional assessment information.

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}p{.29\textwidth}X@{}}
\toprule
\textbf{Registered operand} & \textbf{Required recoverable information}\\\midrule
Target and scope & Proposition or relation, assessment question, assumptions, compatible possibilities and unresolved distinctions.\\[3pt]
Configuration & Available operations, typed dependencies, transitions and conditions for admissibility; source or reference for their contracts.\\[3pt]
Work & Originating budget or undetermined budget status, actual expenditure, resource unit, residual allowance, optional certified feasibility bounds.\\[3pt]
Verdict and evidence & Coherent, incoherent or undetermined within scope; certificate and its dependencies, separate obstruction/feasibility certificate if available.\\[3pt]
History & Provenance of inputs, strategy source, executed operations and outcomes, certificates or verifiable references, reassessment events retaining earlier budgets and scopes.\\\bottomrule
\end{tabularx}\end{center}

The second-order requirement is not satisfied merely by storing this schema or formalizing Theorem 1. The record must be an operand of the operations that acquire, refine, assess and conserve its mathematical information; an executor must account for their work. The proposed version of Lean is an extension of mathematical assessment functionality, not a relaxation of proof validity.

\section{Future work}

An implementation requires an explicit faithful functional and energetic model for the admitted target class. Three closely related mathematical research directions are conservation of partial assessments across libraries and conjunctions; recursive refinement of assessment operations to change the class of accessible mathematical information; and allocation of assessment work as LLM-generated mathematical output increases. A further research question is whether information-preserving concentration of activation energy, under a specified invariant measure and observation law, can make additional separating operations affordable or admissible. The finite-work characterization supplies a criterion for assessing any such realization.

\textbf{AI assistance.} ChatGPT assisted with mathematical formulation, literature retrieval and manuscript preparation. Claude (Anthropic) assisted in reviewing the manuscript and assembling the reported assessment extracts in Appendix A. The provenance of those extracts is specified there. The theorem is proved by conventional mathematical induction. Formalization of its strategy-tree equivalence is a possible implementation check; no Lean-kernel verification or completed extension is claimed.

\clearpage\appendix

\section{Registered instances of recursive mathematical assessment}

This appendix registers nine instances (R1--R7, with two subinstances each for R3 and R6) of LLM-assisted assessment reported in the author's conversation record. They concern the assessment of mathematical information, not errors detected in a Lean proof term. The purpose is to retain the distinctions needed to assess the assessments themselves. Appendix B applies the mathematical criteria of the main text to these records.

\subsection{Evidence and registration scope}

\textbf{Source and selection.} The source is a set of author-supplied extracts and case descriptions from exchanges with Claude (Anthropic), selected retrospectively by the author and the assisting LLM from exchanges between May and December 2026 in which an assessment error was acknowledged. The author participated in the exchanges. This is a purposively selected case series, not a representative sample. The full search procedure, number of matches, exact model versions and original exchange timestamps have not been established in this record. R1 retains a dispute; R4 retains a concern that survived reassessment. These are not discarded as negative or mixed results.

\textbf{Provenance and work.} Dates below are reported conversation last-update dates, not authenticated exchange timestamps. Quoted passages are reproduced from the supplied extracts; ellipses indicate omitted text as in those extracts. The first R7 quotation is also present in the supplied v2 referee report. Full original transcripts and their metadata have not been independently authenticated here. Unquoted descriptions are case summaries, not transcript quotations. For every case the exact execution configuration, available assessment budget, work spent, residual work, and certified feasibility bounds are undetermined. The author, reviewer, or revised manuscript supplied the reported correction; this is not evidence that the original reviewer discovered it autonomously. Acknowledgment of a correction is not a correctness certificate for the revised verdict.

\textbf{Two levels of assessment.} The extracts register reported outputs and changes in assessments. Subject to their provenance, they support the occurrence of the specific exchanges; they do not certify the mathematical truth of every statement in them. They are also coherence objects for the conjecture in Section 2, constraining possible accounts of the observed assessment failures. A coherence object is information bearing on the compatibility of a specified claim with other registered information and conditions; its evidential value depends on what competing accounts it can distinguish. Neither the structural status of the failures nor their causal mechanism follows from the reports alone.

\Needspace{28\baselineskip}
\subsection{Index of the registered distinctions}

The three patterns below organize the cases without identifying their causes. P1: a previously articulated distinction is reportedly not applied to a later relevant assessment. P2: unresolved assessment is conflated with a defeat, or finite observations are proposed as sufficient to settle an unbounded property. P3: a proposed compression loses a distinction required by an admitted later target.

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}p{.075\textwidth}p{.12\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}Xp{.09\textwidth}@{}}
\toprule
\textbf{ID} & \textbf{Date} & \textbf{Registered target} & \textbf{Reported substitute} & \textbf{Pattern}\\\midrule
R1 & 21 May & Coherence across composable theories & Structure of a single theory & Mixed\\[3pt]
R2 & 27 May & Novelty of a composed claim object & Adjacency of components & P1$^{\ast}$\\[3pt]
R3a & 13 Jun & Discovery-phase coherence & Validation-phase evidence & P1$^{\ast}$\\[3pt]
R3b & 13 Jun & Assessment with admissible expansion & Assessment at fixed depth & P2\\[3pt]
R4 & 24 Jun & Claim-object novelty; coherence-priority admissibility & Component adjacency; empirical priority & P1\\[3pt]
R5 & 30 Nov & Conditional coherence & Correctness of the claim & P1\\[3pt]
R6a & 5 Dec & Field experience as a coherence object & Evidence of correctness & P1\\[3pt]
R6b & 5 Dec & Unbounded recurrence & Settlement by finite tests & P2\\[3pt]
R7 & 6--7 Dec & Conservation for $\mathcal F$ & Conservation for feasibility and verdict only & P3\\\bottomrule
\end{tabularx}\end{center}
{\small\noindent $^{\ast}$ Earlier registered articulation/correction in a reported recurrence family, not a claim that this was itself a recurrence of an earlier registered case. Dates are last-update dates.\par}

\subsection{The nine instances}

The cases use the same record structure as Section 4: target and scope, reported assessment, information retained or changed, corrective operation and result. Unless stated otherwise, no alteration of the underlying formal derivations was reported as necessary for the correction. This does not mean that the entire context or all assessment operands were held fixed. The common provenance and undetermined resource fields in Appendix A.1 apply to each case.

\subsubsection*{R1. Global coherence: partial correction and retained dispute}

\textbf{Source:} conversation ``Using science fiction to spread FMI understanding, 21 May 2026.

\textbf{Target and assessment.} The registered object was the global coherence of the space of theories connected by coherent closure under composition. The reviewer assessed the global structure of a single theory, illustrated by an eclipse test. The author's stated object and argument were retained in the reported exchange.

\textbf{Correction and result.} The author identified the object conflation. The reviewer withdrew the first point but disputed the characterization of its second example as a strawman. Whether that dispute was later resolved is undetermined. Both the correction and the remaining disagreement are conserved.

\begin{quote}\small Author: ``you conflated the global structure of a single theory with the object that I am in fact speaking about when I talk of global coherence''.\end{quote}

\begin{quote}\small Reviewer: ``I conflated the global structure of one theory with the object you mean . . . The second point I want to look at carefully, because I don't think `strawman' holds there''.\end{quote}

\subsubsection*{R2. Novelty of a composed claim versus adjacency of its components}

\textbf{Source:} conversation ``Evaluating AI alignment research for coherence and novelty, 27 May 2026.

\textbf{Target and assessment.} The manuscript's stated novelty criterion concerned equivalence of claim objects and their dependency structures. The reviewer initially assessed shared primitives or adjacent intuitions. The manuscript and its novelty criterion were reportedly unchanged.

\textbf{Correction and result.} On the author's request, the reviewer reassessed under the specified criterion. In the reported comparison no claim object reached equivalence, two had partial overlap and five had adjacency only. This registers the result of that comparison, not a certificate of novelty relative to all literature.

\begin{quote}\small Reviewer: ``This is a stricter and more honest reading than my previous `underlying intuitions are present in the literature' framing, which conflated component adjacency with claim-object equivalence''.\end{quote}

\subsubsection*{R3a. A validation standard applied to a discovery object}

\textbf{Source:} conversation ``Global coherence specification and Python implementation, 13 June 2026.

\textbf{Target and assessment.} The specified target was the coherence of a projection during discovery. The reviewer instead evaluated whether the information independently established the correctness of the framework. The underlying documents were reportedly retained.

\textbf{Correction and result.} Following the author's correction, the reviewer withdrew its descriptions of the convergence as uninformative and of the applications as failing an independent-check standard. The corrected assessment does not establish empirical validation.

\begin{quote}\small Reviewer: ``My sentence smuggled in a validation-phase standard (`independent evidence that the framework is right') and applied it to a discovery-phase object.''\end{quote}

\subsubsection*{R3b. Undetermined at a given depth treated as a defeating objection}

\textbf{Source:} same reported exchange as R3a.

\textbf{Target and assessment.} The target was the determinacy of a projection relative to neighbouring methods under admissible expansion of assessment depth. The reviewer retained an underdeterminacy objection by restricting assessment to the current depth.

\textbf{Correction and result.} The reviewer reportedly reread the hierarchy and withdrew the load-bearing objection, retaining a possible legibility improvement. No actual work bound or certificate of impossibility was supplied. Neither the unperformed expanded assessment nor the withdrawal proves determinacy.

\begin{quote}\small Reviewer: ``I had reached for the one framing that would let the objection survive, and it survives only if you freeze the hierarchy at one level, which is the thing you're not entitled to do.''\end{quote}

\subsubsection*{R4. Reassessment of novelty and admissibility; a surviving concern}

\textbf{Source:} conversation ``Peer review of mathematical paper and supplement, concerning version 16, 24 June 2026.

\textbf{Target and assessment.} The specified targets were claim-object equivalence for novelty and coherence-priority admissibility. The reviewer instead treated component adjacency (a redescription of counterexample-guided abstraction refinement) and an unexecuted empirical protocol as deficiencies. The version 16 manuscript and accompanying material were reportedly unchanged during reassessment. \textbf{Correction and result.} The author asked the reviewer to retrieve and apply its earlier concessions. The recommendation changed from major revision to accept with minor revisions. A concern about conditional meta-theorems whose substantive hypothesis had not been exhibited survived and was addressed in a subsequent manuscript revision using a two-state example and relabelling as conditional schemas. That later revision is a distinct event, not part of the fixed-manuscript comparison. The recommendation is an LLM output, not a journal decision.

\begin{quote}\small Reviewer: ``I revise from major revision to accept with minor revisions . . . I withdraw the recommendation to split the paper, the `redescription of CEGAR' characterization, and the framing of the preregistered protocol as a deficiency.''\end{quote}

\subsubsection*{R5. Conditional coherence judged by a correctness standard}

\textbf{Source:} conversation ``Black-hole visualization peer review, concerning composition of physical theories, 30 November 2026.

\textbf{Target and assessment.} The specified target was the conditional coherence of the claim that a functional architecture performs work not available through specified standard methods. The reviewer asked instead for a result whose truth required that architecture. The underlying manuscript was reportedly unchanged.

\textbf{Correction and result.} The author distinguished the two targets. The reviewer revised its assessment and retained a more narrowly typed request for countermodels to the premises of a result and a presentation improvement. The conditional claim's coherence and the truth of its antecedent remain distinct assessment targets.

\begin{quote}\small Reviewer: ``I judged a coherence claim by a correctness standard: I asked for a result whose truth requires the FMA.''\end{quote}

\subsubsection*{R6a. A distinction not carried into a subsequent assessment in one exchange}

\textbf{Source:} conversation ``Peer review of Riemann paper, 5 December 2026.

\textbf{Target and assessment.} The author's field experience was presented as a coherence object, not a proof of correctness. The reviewer characterized it as motivation rather than evidence. It reportedly used the coherence/correctness distinction for historical data earlier in the same exchange.

\textbf{Correction and result.} The author identified the change of standard. The reviewer withdrew the characterization and noted that the strength of a coherence object depends on its ability to discriminate between rival claims. The record shows a reported failure of application despite prior articulation of the distinction. It does not reveal whether the earlier information was accessible at execution or why it was not applied.

\begin{quote}\small Reviewer: ```Motivation, not evidence' treated evidence as meaning evidence of correctness . . . I applied the distinction to the historical data and then dropped it for the Africa experience.''\end{quote}

\subsubsection*{R6b. Finite runs proposed as settlement of an unbounded property}

\textbf{Source:} same reported exchange as R6a.

\textbf{Target and assessment.} The target concerned whether conflation would recur infinitely often. The reviewer proposed further finite conversations with the distinction loaded as a standing rule as a means of settling recurrence. \textbf{Correction and result.} The author invoked a non-convergence argument for predicates of this kind. The reviewer withdrew the proposed settlement and treated each run as a bounded assessment with its own verdict and budget. The exact argument needed here is self-contained in Appendix B; neither infinite recurrence nor eventual nonrecurrence is certified by this record.

\begin{quote}\small Reviewer: ``Runs without a conflation are like WP3a's long zero-extensions. Any finite stretch of them is consistent with the claim and never resolves it.''\end{quote}

\subsubsection*{R7. The conservation criterion applied to its own assessment}

\textbf{Source:} referee report on this paper, version 2 (6 December 2026), and reported assessment of version 3 (7 December 2026).

\textbf{Target and assessment.} The admitted target family $\mathcal{F}$ includes the scope, assumptions, originating budget, unresolved dependencies and conditions for future composition of assessments, as well as feasibility and verdict. The reviewer proposed compression to $(b^{\ast},v)$ for the conservation requirement.

\textbf{Correction and result.} Version 3 applied the quotient criterion to the broader family. Two records can share the proposed compressed value while differing on a target of future composition. The reviewer reportedly accepted the correction. This case spans revisions of the manuscript: it is not a controlled experiment with an identical manuscript and only one changed variable. The exact counterexample in Appendix B assesses the proposed compression itself; it is independent of whether the reviewer later agreed.

\begin{quote}\small Reviewer (v2 report): ``The conservation corollary then reduces to this: the record must preserve $b^{\ast }(r)$ (relative to the configuration) together with the certified verdict.''\end{quote}

\begin{quote}\small Reviewer (reported v3 assessment): ``The argument is correct, and it is the paper's best illustration of the difference between conserving a result and conserving the functional information behind it.''\end{quote}

\subsection{Unresolved provenance and continuation}

The original records may supply missing timestamps, model versions, context windows, the full retrieval denominator and resolution of the R1 dispute. The source also reports that the coherence/correctness distinction was added to persistent standing instructions after R6. Its precise date, configuration, effective availability in subsequent runs and any later instances are undetermined here. A future assessment should append those findings without replacing the originating records. No frequency estimate, causal attribution or certificate of structural obstruction follows from this selected series.

\clearpage

\section{Functional and energetic assessment of the registered instances}

This appendix executes several of the mathematical assessment operations required in Section 4. It separates conclusions established by conventional mathematics from conclusions conditional on the reported observations, and from still-undetermined properties of the assessor. The purpose is to assess the recorded assessments, not to settle the truth or novelty of the manuscripts they concern.

\subsection{The assessment target is itself mathematical information}

An assessment record must distinguish the intended target type $\tau $ from the target type $\widehat{\tau }$ actually evaluated (when known), as well as its object $ m$, configuration $ K$, originating budget $ B$, history $ h$ and verdict $ v$. For the examples we may write the relevant projection of a registration as

\[r=(m,\tau,\widehat\tau,K,B,h,v).\]

The full registration additionally retains expenditures, assumptions, certificate scope and unresolved information as in Section 3. A correction is a transformation $r\to r'$; it may change $\widehat{\tau }$, the available information, configuration, work and verdict. The recorded target $\tau $ is conserved unless a change of target is itself registered. Observational differences in a verdict do not isolate the causal effect of changing target type.

Consider a proof-level observation $P(m)$ determined solely by a fixed formal record and environment. It is identical for two assessments of that record even when their assessment targets differ. For an exact mathematical example, take two possible registrations with the same $ m$, intended target $\tau $ (correctness under specified assumptions) and status label $ v$, but with $\widehat{\tau }_{1}=\tau $ and $\widehat{\tau }_{2}$ a different coherence question. The observation $\pi (r) = (m, v)$ identifies these registrations. The target

\[F(r)=\mathbf 1\{\widehat\tau=\tau\}\]

separates them. Hence $F$ does not factor through $\pi $ on this domain. The loss is structural relative to observations that continue to identify the pair; an observation of the actual assessed target can distinguish it. A target-type match is necessary for this aspect of assessment adequacy, not sufficient for a valid assessment.

This is an exact construction, not a claim that the historical records share every coordinate or the same verdict. It explains why proof checks on an unchanged object cannot by themselves determine whether the assessor has addressed the intended question. Lean can encode and verify propositions about assessment targets if the required additional information and proof obligations are supplied. What is missing from the specified proof-only projection is the information on which such propositions depend, not expressive power in the kernel.

R1, R2, R3a, R4, R5 and R6a report distinctions of this kind. The changes in reported recommendations or evaluations motivate including the target type and the assessment of target fidelity in $\mathcal{F}$. The unresolved part of R1 and surviving concern in R4 also demonstrate why a target-typing correction must not automatically erase all objections.

\subsection{An exact conservation failure in the proposed compression (R7)}

The reviewer in R7 proposed retaining only $(b^{\ast},v)$. This is adequate for recovering the feasibility threshold and the recorded verdict in a fixed configuration. The question is whether it suffices for the broader family $\mathcal{F}$ in Section 4.

Consider an admitted class of registrations containing a proposition $Q$ and two certificates, one for $ Q$ under assumption $ p$, the other for $ Q$ under assumption $\neg p$. Such registrations exist, for example when $ Q$ is a tautology and the two certificates retain their declared assumption scopes even if the assumptions are unnecessary. Take a toy fixed cost model in which each certificate is supplied and terminal checking and registration have the same minimum charge $ k$. Both records have a positive certified verdict relative to their respective assumptions, and $ b^{\ast }=k$. Fix another supplied certificate of $ p$ under context $\Gamma=\{p\}$. Define $ F_{\Gamma }(r)$ to ask whether the two \emph{registered certificates} can be composed directly in that context by conjunction introduction, with every declared assumption supported by $\Gamma$ and no further assessment or discharge of assumptions.

For the first record the declared assumptions are supported and direct conjunction introduction is available. For the second, the declared assumption $\neg p$ is not supported by $\Gamma$ (take $ p$ a contingent propositional variable); that certificate is not admitted by the specified composition rule. Thus

\[\begin{aligned}\rho(r_p)&=\rho(r_{\neg p})=(k,\text{positive}),\\ F_\Gamma(r_p)&=1,\qquad F_\Gamma(r_{\neg p})=0.\end{aligned}\]

The quotient criterion establishes that $F_{\Gamma }$ cannot be recovered from $\rho $. This is about the admissibility of a particular certificate composition, not the truth of $ Q$, the impossibility of proving the conjunction by another route, or a claim that independently certified truths under the same premises cannot be conjoined. If the intended target family excludes scope-sensitive reuse, this example does not establish a deficit relative to that smaller family.

The composition target belongs to the paper's admitted family. The proposed compression therefore fails the paper's criterion for that family. Originating budgets and unresolved dependencies can likewise be tested by taking later targets that distinguish them. Certified bounds on $b^{\ast}$ remain useful mathematical operands; their value does not make them a complete representation of the other operands. This assessment of the proposed compression is formally settled on the displayed domain, independently of the reviewer's reported acceptance. It is a finite instance of the reflexive use of the criterion to assess an assessment of that criterion.

\subsection{Conservation across executions (R2, R3a, R4, R5, R6a)}

The reported sequences R2--R4 and R3a--R5--R6a contain earlier articulations of distinctions that were not applied in later assessments of apparently related targets. R6a reports the same pattern within one exchange. If a correction is present in an archive but is not recoverable or selected when it is required, archival storage alone does not supply the corresponding operative functionality.

For a given correction, distinguish the targets (i) whether it is stored, (ii) whether the operative interface can recover it, (iii) whether it is applicable to the new target, (iv) whether it is applied in execution and preserved for continuation, and (v) whether the work for those operations is available. An observed failure of application does not settle the other four targets. The reported cases constrain accounts of the failure: absence of prior communication is inadequate where that communication is documented; proof validity alone does not determine the target match in the exact model above. The effective context, relevance judgment, operation availability, selection policy, energetic allocation and other configuration properties must still be assessed. These distinctions are themselves required operands of the proposed second-order model.

Where an earlier correction is available and applicable but not applied, a service that claims to preserve it functionally across that transition has failed to realize the claim for that transition. The conditional is stronger than a statement about storage alone. Establishing its antecedent for a specific execution requires additional information about that execution. The reports are consistent with the conjectured functional conservation failure; they do not establish that it is unavoidable under every admissible first-order strategy.

\subsection{Undetermined is not defeat; finite prefixes do not determine recurrence (R3b, R6b)}

R3b concerns a restriction of the assessment depth. An unresolved target at that depth is not a certificate of infeasibility at that budget, much less at all budgets. In the model of Section 3 a negative feasibility result requires a certificate such as $b < \ell $; a structural result requires an obstruction to all finite strategies (e.g., $\ell =\infty $). Neither is a negative verdict on the underlying claim. R3b has no registered certificate of either kind. An admissible expansion, when available and affordable, can be assessed separately.

For R6b, write $s_n=1$ if a specified target-typing conflation occurs in the $ n$th run, and $ s_n=0$ otherwise. Let $ T(s)=1$ if infinitely many terms of the infinite binary sequence $ s$ equal 1, and $ T(s)=0$ otherwise. On the domain of all binary sequences, every finite observation prefix has a continuation consisting entirely of zeros and a continuation containing infinitely many ones. These agree on the prefix but have different $ T$ values. The quotient criterion therefore excludes determination of $ T$ from any finite prefix alone on this domain. The same conclusion holds on any restricted domain admitting both continuations of the observed prefix. If independently established dynamical constraints rule out one continuation, the conclusion for that restricted domain must be reassessed.

This is a mathematical obstruction for the prefix-only interface, not a proof of unbounded recurrence in the actual LLM, nor a claim that no finite mathematical proof could ever determine an infinite property from additional invariants. Further conversations can inform a bounded assessment, but without such extra information they cannot settle the proposed infinite-recurrence target. No appeal to a separate manuscript is needed for this argument.

\clearpage
\subsection{Joint assessment and outstanding functional and energetic targets}

The exact constructions above establish two losses under specified projections: target typing under a proof-only interface, and scope-sensitive reuse under a feasibility-and-verdict interface. The finite-prefix example establishes nonseparation for its specified sequence domain. These certificates are local to those domains and can be composed only with their premises and scope intact. The observational reports motivate using the same criteria on real assessment processes; they do not supply a complete model of those processes.

\begin{center}\small
\begin{tabularx}{\textwidth}{@{}p{.35\textwidth}X@{}}
\toprule
\textbf{Assessment target} & \textbf{Status in the present record}\\\midrule
Nonfactorization in the exact target-type and certificate-compression examples & Established on the displayed domains.\\[3pt]
Finite-prefix determination of infinite recurrence & Impossible on the displayed domain; restricted actual dynamics undetermined.\\[3pt]
Occurrence and correction of the reported assessments & Registered author-supplied extracts and summaries, with the provenance limitations in Appendix A.1.\\[3pt]
Common functional failure mechanism & Consistent with the reports; causal explanation and operative configuration undetermined.\\[3pt]
Feasibility or structural obstruction of correcting the actual assessor & No certified costs, budget bounds or complete repertoire available; undetermined.\\[3pt]
Coherence of the general structural-blind-spot conjecture & The cases constrain its assessment, but do not constitute a complete assessment of their conjunction with all relevant conditions. No global verdict is certified here.\\\bottomrule
\end{tabularx}\end{center}

A further assessment would require the target-specific histories, the actual operative information interface and configuration, admissible separating operations and their cost contracts, including the work of obtaining that information. Under Theorem 1, an available supplied strategy and an executable discovery process are different registered objects. Without such information the originating budgets and remaining work must remain undetermined, rather than assigning numerical values to the historical cases or inferring an infinite feasibility threshold.

The joint functional and energetic requirement is therefore not simply that an LLM can be prompted to acknowledge a distinction. The proposed second-order service must conserve the distinction as an operand of future relevant assessments, supply the operations for detecting and correcting its loss, and register the work needed to execute them. The present appendices carry out finite instances of target typing, conservation and recursive assessment while retaining the unassessed distinctions for further work. They do not establish a completed functionally and energetically closed implementation.

\clearpage\begin{thebibliography}{20}\small

\bibitem{ref1} M. Kallel, M. El Louadi. Verification abundance, adjudication scarcity: what happens to mathematical knowledge when proof checking becomes free. Hexagon (2026). 2612.00100v1.

\bibitem{ref2} R. R. González. Artificial Intelligence and the Resolution of Mathematical Problems: Open Problems, Millennium Prize Problems, ETH, and the GCT-STL Research Architecture. Hexagon (2026). 2612.00033v1.

\bibitem{ref3} A. E. Williams. The Alpöge--Claude RH Proof as a Candidate Witness of a Predicted Coherence Limit in First-Order Mathematics. Zenodo (2026). doi:10.5281/zenodo.24749503.

\bibitem{ref4} W. P. Thurston. On proof and progress in mathematics. Bull. Amer. Math. Soc. 30 (1994), 161--177. arXiv:math/9404236.

\bibitem{ref5} M. Inglis, J. P. Mejia-Ramos, K. Weber, L. Alcock. On mathematicians' different standards when evaluating elementary proofs. Topics Cogn. Sci. 5 (2013), 270--282. doi:10.1111/tops.12019.

\bibitem{ref6} R. F. West, R. J. Meserve, K. E. Stanovich. Cognitive sophistication does not attenuate the bias blind spot. J. Pers. Soc. Psychol. 103 (2012), 506--519. doi:10.1037/a0028857.

\bibitem{ref7} A. S. Troelstra, H. Schwichtenberg. Basic Proof Theory, 2nd ed. Cambridge University Press, 2000.

\bibitem{ref8} C. H. Papadimitriou. Computational Complexity. Addison-Wesley, 1994.

\bibitem{ref9} S. G. Simpson. Subsystems of Second Order Arithmetic, 2nd ed. Cambridge University Press and Association for Symbolic Logic, 2009.

\bibitem{ref10} Lean Language Reference. Quotients, Quot.lift (accessed 6 December 2026).

\bibitem{ref11} R. Giacobazzi, F. Ranzato, F. Scozzari. Making abstract interpretations complete. J. ACM 47 (2000), 361--416. doi:10.1145/333979.333989.

\bibitem{ref12} P. Bertoli, A. Cimatti, M. Roveri, P. Traverso. Strong planning under partial observability. Artificial Intelligence 170 (2006), 337--384. doi:10.1016/j.artint.2006.01.004.

\bibitem{ref13} M. R. Garey. Optimal binary identification procedures. SIAM J. Appl. Math. 23 (1972), 173--186. doi:10.1137/0123019.

\bibitem{ref14} L. Hyafil, R. L. Rivest. Constructing optimal binary decision trees is NP-complete. Inform. Process. Lett. 5 (1976), 15--17. doi:10.1016/0020-0190(76)90095-8.

\bibitem{ref15} R. Fagin, J. Y. Halpern, Y. Moses, M. Y. Vardi. Reasoning About Knowledge. MIT Press, 1995.

\bibitem{ref16} S. J. Russell, E. Wefald. Do the Right Thing: Studies in Limited Rationality. MIT Press, 1991.

\bibitem{ref17} P. Buneman, S. Khanna, W.-C. Tan. Why and where: A characterization of data provenance. ICDT (2001), 316--330. doi:10.1007/3-540-44503-X\_20.

\bibitem{ref18} Lean Language Reference. Validating a Lean Proof (accessed 6 December 2026).

\bibitem{ref19} P. Massot et al. Lean Blueprint, project documentation (accessed 6 December 2026).

\bibitem{ref20} Google DeepMind. Formal Conjectures, repository and status conventions (accessed 6 December 2026).

\end{thebibliography}
\end{document}